\documentclass[11pt]{article}
\usepackage{libertine}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage[colorlinks=false]{hyperref}
\usepackage{microtype}
\hypersetup{pdftitle={Domination and total domination in unit graphs of rings},
  pdfauthor={Responsible person: Yufeng Liu}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Gc}{\overline{G}}

\title{Domination and total domination in unit graphs of rings}
\author{Responsible person: Yufeng Liu\\Hokkaido University\\ORCID 0009-0006-8032-7848\\{\small(Primarily AI-generated text; no human author claimed)}}
\date{Version 2, 31 December 2026}

\begin{document}
\maketitle

\begin{abstract}
The unit graph of a ring $R$ has vertex set $R$, and distinct $x,y$ are adjacent if $x+y$ is a unit. Du and Gan asked whether the domination number and the total domination number of this graph agree when the Jacobson radical of $R$ is nonzero, and whether they agree for $\Z/n\Z$ when $n$ is a product of at least five distinct primes. We prove that the answer to the first question is yes, for every ring, and that the answer to the second is no: for every prime $p\ge11$ and $n=210p$ the domination number is $13$ and the total domination number is $14$. The results are formally verified in Lean~4.
\end{abstract}

\section{Introduction}
Rings are associative with identity $1\ne0$; they need not be commutative or finite unless stated. The \emph{unit graph} $G(R)$ has vertex set $R$, and distinct $x,y$ are adjacent if $x+y\in R^\times$. The \emph{closed unit graph} $\Gc(R)$ has the same adjacency rule but allows $x=y$, so it may have loops. A set $D$ is \emph{dominating} if every vertex outside $D$ has a neighbour in $D$, and \emph{total dominating} if every vertex has a neighbour in $D$; the least cardinalities are $\gamma$ and $\gamma_t$.

Du and Gan~\cite{dg} studied these numbers for finite commutative rings. They proved that $\gamma(G(R))=\gamma_t(\Gc(R/J(R)))$ when $|J(R)|\ge2$, and ended with two open problems~\cite[Section~5]{dg}:
\begin{itemize}
\item[1.] Is $\gamma(G(\Z_n))=\gamma_t(G(\Z_n))$ when $n=p_1p_2\cdots p_m$ with $m\ge5$ and $p_1<\dots<p_m$ primes?
\item[2.] Is $\gamma(G(R))=\gamma_t(G(R))$ when $|J(R)|>1$?
\end{itemize}

\begin{theorem}\label{closed}
For every ring $R$, $\gamma_t(G(R))=\gamma_t(\Gc(R))$.
\end{theorem}

\begin{theorem}\label{two}
For every ring $R$ with $J(R)\ne0$, $\gamma(G(R))=\gamma_t(G(R))=\gamma_t(\Gc(R))$.
\end{theorem}

\begin{theorem}\label{one}
For every prime $p\ge11$,\; $\gamma(G(\Z_{210p}))=13<14=\gamma_t(G(\Z_{210p}))$.
\end{theorem}

Theorem~\ref{two} answers problem~2 positively, and Theorem~\ref{one} answers problem~1 negatively, with infinitely many counterexamples at $m=5$.

\section{Proof of Theorem~\ref{closed}}
A total dominating set of $G(R)$ is one of $\Gc(R)$, so only $\gamma_t(G(R))\le\gamma_t(\Gc(R))$ needs proof. Let $D$ be total dominating in $\Gc(R)$: for every $x$ there is $d\in D$ with $x+d\in R^\times$. Then $D\ne\emptyset$, and for any $c\in R$ the translate $D+c$ has the same property, because $x+(d+c)=(x+c)+d$. So we may assume $0\in D$. Now take $x\in R$ and $d\in D$ with $x+d\in R^\times$. If $d\ne x$, then $d$ is a neighbour of $x$ in $G(R)$. If $d=x$, then $2x$ is a unit; as $2$ is central, $x$ is a unit, so $x\ne0$ and $0\in D$ is a neighbour of $x$ in $G(R)$. Hence $D$ is total dominating in $G(R)$. \qed

\section{Proof of Theorem~\ref{two}}
Since $\gamma\le\gamma_t$, by Theorem~\ref{closed} it suffices to turn a dominating set $D$ of $G(R)$ into a total dominating set of $\Gc(R)$ that is no larger. Let $J=J(R)$, choose $0\ne j\in J$, and let $s(z)\in R$ be a representative of $z\in R/J$. Let $A$ be the set of classes meeting $D$, and $F$ the set of classes entirely contained in $D$, so $F\subseteq A$. Put
\[T=\{s(z):z\in A\}\cup\{1-s(z):z\in F\}.\]
Recall that $u+t\in R^\times$ whenever $u\in R^\times$ and $t\in J$, so whether $x+y$ is a unit depends only on the classes of $x$ and $y$.

\emph{$T$ is total dominating in $\Gc(R)$.} Let $x\in R$ have class $z$. If $z\in F$, then $x+1-s(z)\in 1+J$. If $z\notin F$, some $y$ in the class $z$ lies outside $D$; take a neighbour $d\in D$ of $y$. The representative of the class of $d$ lies in $T$, and its sum with $x$ is a unit.

\emph{$|T|\le|D|$.} The set $D$ contains an element of each class in $A$, and for $z\in F$ it contains the two distinct elements $s(z)$ and $s(z)+j$. So there is an injection from the disjoint union of $A$ and $F$ into $D$, and $|T|\le|A|+|F|\le|D|$. \qed

\begin{remark}
The counting step is the one in~\cite[proof of Theorem~1]{dg}. What was left open there is exactly the passage from $\Gc$ to $G$ provided by Theorem~\ref{closed}, which also gives a way to construct a total dominating set of $G(R)$ from one of $\Gc(R)$: translate it so that it contains $0$.
\end{remark}

\section{Proof of Theorem~\ref{one}}
Let $p\ge11$ be prime and $n=210p$; the integers $0,\dots,10$ are distinct in $\Z_p$. By the Chinese remainder theorem $\Z_n\cong\Z_2\times\Z_3\times\Z_5\times\Z_7\times\Z_p$, and $x+d$ is a unit if and only if all five coordinates of $x+d$ are nonzero. For $x=(x_1,\dots,x_5)$ put $y(x)=\sigma x_5$, where $\sigma=1$ if $x_1=0$ and $\sigma=-1$ if $x_1=1$. A vertex with \emph{label} $(a,b,c,e,k)$, where $0\le k\le 10$, is $(a,b,c,e,\pm k)$ with the sign $+$ if $a=0$ and $-$ if $a=1$. If $d$ has this label and $x_1+a\ne0$, then $x_5+d_5\ne0$ exactly when $y(x)\ne k$. Hence adjacency between $x$ and such a $d$ does not depend on $p$: it holds if $x_1\ne a$, $x_2+b$, $x_3+c$, $x_4+e$ are nonzero and $y(x)\ne k$. So $x$ only matters through $(x_1,\dots,x_4)$ and through $y(x)$ if $y(x)\in\{0,\dots,10\}$, all other values of $y(x)$ behaving alike. Moreover $x$ is the vertex with label $(a,b,c,e,k)$ if and only if $(x_1,\dots,x_4)=(a,b,c,e)$ and $y(x)=k$.

\subsection*{Upper bound for $\gamma$}
The $13$ vertices with the labels
\begin{center}\small
$(1,0,2,1,5)$, $(1,1,0,4,6)$, $(0,0,4,3,4)$, $(0,1,0,0,5)$, $(1,2,1,2,3)$, $(0,2,2,5,9)$, $(1,1,4,0,4)$, $(1,0,3,6,8)$, $(0,1,3,1,2)$, $(1,2,1,3,9)$, $(0,0,1,4,3)$, $(1,2,2,4,3)$, $(0,2,4,2,7)$
\end{center}
form a dominating set: by the previous paragraph this amounts to checking $2\cdot3\cdot5\cdot7\cdot12=2520$ cases.

\subsection*{Lower bound for $\gamma_t$}
\begin{lemma}\label{six}
Given at most six points of $\Z_3\times\Z_5\times\Z_7\times X$, where $X$ is any nonempty set, some point agrees with each of them in at least one coordinate.
\end{lemma}
\begin{proof}
We must choose one value in each coordinate so that every given point takes at least one of the chosen values. Three points are dealt with by any three coordinates, one each. If some first-coordinate value is taken by three of the points, choose it; at most three points remain. If there are at most five points and no such value exists, then either there are at most three points or two of them share the first coordinate, and again at most three remain. So assume there are six points and each of the three first-coordinate values is taken by exactly two. Choosing one of these values leaves four points and three coordinates. If two of the four agree in one of the last three coordinates, choose their common value and give each of the other two points its own coordinate. Hence we are done unless, for each choice, the four remaining points are pairwise distinct in each of the last three coordinates. But any two of the six points avoid at least one of the three first-coordinate values, so then all six points would have distinct second coordinates, which is impossible in $\Z_5$.
\end{proof}

Let $D$ be a total dominating set of $G(\Z_n)$, fix $t\in\Z_2$ and let $D_t=\{d\in D: d_1=t\}$. Suppose $|D_t|\le6$. By Lemma~\ref{six} with $X=\Z_p$ there are $a,b,c,f$ such that every $d\in D_t$ satisfies $d_2=a$, or $d_3=b$, or $d_4=c$, or $d_5=f$. Take $x=(1-t,-a,-b,-c,-f)$. A neighbour $d\in D$ of $x$ has $x_1+d_1\ne0$, so $d\in D_t$; then one of $x_2+d_2,\dots,x_5+d_5$ is zero, a contradiction. Hence $|D_0|,|D_1|\ge7$ and $|D|\ge14$.

\subsection*{Lower bound for $\gamma$}
Let $H=K_3\times K_5\times K_7\times K_p$: two points of $\Z_3\times\Z_5\times\Z_7\times\Z_p$ are adjacent if they differ in every coordinate. A set $D$ of vertices of $G(\Z_n)$ yields
\[A=\{(d_2,\dots,d_5): d\in D,\ d_1=0\},\qquad B=\{-(d_2,\dots,d_5): d\in D,\ d_1=1\},\]
with $|A|+|B|\le|D|$. For a set $S$ of points let $U(S)$ be the set of points that agree with every $s\in S$ in some coordinate. If $D$ is dominating then $U(A)\subseteq B$ and $U(B)\subseteq A$. We show that these two inclusions force $|A|+|B|\ge13$.

For $b\in\Z_3$ and $c\in\Z_5$ write $U_b(S)=\{u\in U(S):u_1=b\}$ and $U_{bc}(S)=\{u\in U_b(S):u_2=c\}$. Let $r=\#\{s\in S:s_1\ne b\}$ and $r'=\#\{s\in S:s_1\ne b,\ s_2\ne c\}$.
\begin{itemize}
\item[(i)] If $r\le1$ then $|U_b(S)|\ge7p$; if $r=2$ then $|U_b(S)|\ge p$; if $r=3$ then $|U_b(S)|\ge6$.
\item[(ii)] If $r'=0$ then $|U_{bc}(S)|\ge7p$; if $r'\le2$ then $|U_{bc}(S)|\ge2$.
\end{itemize}
For (i) and (ii) one gives each of the $r$ (or $r'$) remaining points its own coordinate among the free ones. In (i) with $r=3$: if two of the three points agree in one of the last three coordinates, using that common value leaves a coordinate free, so there are at least $7$ points; otherwise the $3!$ ways of assigning the three points to the three coordinates give six different points. In (ii) with $r'=2$, points $s,t$: if they agree in coordinate $3$ or $4$ there are at least $7$ points, and otherwise $(b,c,s_3,t_4)$ and $(b,c,t_3,s_4)$ are two.

Now suppose $|A|+|B|\le12$ and, by symmetry, $|A|\le|B|$. Choose $b$ such that $S=A$ has at least $\lceil|A|/3\rceil$ points with first coordinate $b$. If $|A|\le1$ then $|B|\ge7p$, and if $2\le|A|\le4$ then $r\le2$ and $|B|\ge p\ge11$; both are impossible. If $|A|=5$, then $r\le3$, so $B$ has at least $6$ points with first coordinate $b$; as $|B|\le7$, at most one point of $B$ has another first coordinate, and (i) gives $|A|\ge7p$, impossible. So $|A|=|B|=6$. If $A$ had three points with first coordinate $b$, then by (i) all six points of $B$ would have first coordinate $b$, and then $|A|\ge7p$. Hence $A$, and likewise $B$, has exactly two points for each first coordinate. Since $6>5$, two points $u,v\in A$ have the same second coordinate $c$. Pick $b\in\Z_3\setminus\{u_1,v_1\}$. For $S=A$ we have $r'\le2$, so (ii) gives two points of $B$ in $U_{bc}(A)$; thus both points of $B$ with first coordinate $b$ have second coordinate $c$. Then for each $b'\ne b$ and $S=B$ we have $r'\le2$, so both points of $A$ with first coordinate $b'$ have second coordinate $c$. Hence for $S=A$ and $(b,c)$ we have $r'=0$, and $|B|\ge7p$, a contradiction. Therefore $|D|\ge13$.

\subsection*{A total dominating set of size 14}
Take the vertices with labels $(a,b,c,e,k)$ where $a\in\{0,1\}$ and $(b,c,e,k)$ is one of
\begin{center}\small
$(0,0,2,1)$, $(2,1,1,3)$, $(0,1,0,5)$, $(0,3,1,3)$, $(2,3,4,2)$, $(1,4,3,7)$, $(2,0,5,4)$.
\end{center}
A vertex $x$ is adjacent to such a $d$ with $a=1-x_1$ if $x_2+b$, $x_3+c$, $x_4+e$ are nonzero and $y(x)\ne k$, and a check of the $3\cdot5\cdot7\cdot12=1260$ cases shows that one of the seven quadruples always satisfies this. \qed

\begin{remark}
Total dominating sets of $\Gc(\Z_n)$ are those of the unitary Cayley graph of $\Z_n$, since negation permutes the vertices (compare~\cite{ar}), and for even $n$ the graph $G(\Z_n)$ is isomorphic to the unitary Cayley graph. That graph is a direct product of complete graphs for squarefree $n$, and the value $\gamma_t(K_3\times K_5\times K_7\times K_p)=7$ behind $\gamma_t(G(\Z_{210p}))=14$ agrees with~\cite[Theorem~4.7]{bu}; see also~\cite{di}.
\end{remark}

\section{Formal verification}
The theorems are verified in Lean~4 (v4.36.0) with Mathlib (v4.36.0); the only axioms used are \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. The finite checks use kernel evaluation. The files are \texttt{UnitDom.lean}, \texttt{UnitDomZ.lean}, \texttt{UnitDomExact.lean} and \texttt{Check/UnitDom.lean} in the directory \texttt{Proofs/} of the repository below, at the commit shown.
\begin{center}
\url{https://github.com/wray-lee/oeis-conjectures-lean}\\
\texttt{704cb1c36078927c124d0ee03d1f8fd75425f61f}
\end{center}
The exported theorems are:
\begin{itemize}
\item \texttt{UnitDom.totalDomNum\_eq\_closed} (Theorem~\ref{closed});
\item \texttt{UnitDom.domNum\_eq\_totalDomNum} (the first equality of Theorem~\ref{two}; the second is Theorem~\ref{closed});
\item \texttt{UnitDom.domNum\_and\_totalDomNum} and\\ \texttt{UnitDom.domNum\_lt\_totalDomNum} (Theorem~\ref{one}).
\end{itemize}

\end{document}